\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\usepackage{xstring}
\newcommand{\rev}{d1d3dbe6956403f9aa805d95d8db5b8f98fd43ddf7f2e8ba6ce1f346372c938c}
\newcommand{\brev}{cb7dda3eb28125e4c664e8cdf8c3f0c325a82f027357a2203d32ae1be619b19a}

\newcommand{\N}{\mathbb N}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\rg}[1]{[#1]}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\Pt}{P_{b,n}}
\newcommand{\Th}{H_{M,N}}

\title{Proper stable compression of tuples of point functions and of one-sided thresholds on grids}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Proper stable compression of point functions and thresholds}

\hypersetup{
  pdftitle={Proper stable compression of tuples of point functions and of one-sided thresholds on grids},
  pdfauthor={Yifeng Li},
  pdfsubject={For functions true at exactly one point of each of b copies of an n-point set with n >= 1, a proper stable compression scheme of size k exists if and only if b(n-1) <= 2k, also under strong stability; for every c there is m >= 2 such that the classes of functions true at exactly one point of each block, on m blocks of m points and on one block of m points and m-1 blocks of 2 points, both have VC dimension m and hollow star number m, the second has a strongly stable proper stable compression scheme of size m, and every proper stable compression scheme for the first has size more than cm. For one-sided thresholds on single coordinates of the grid \{0, ..., N-1\}\textasciicircum M, for M >= 1 the least size is M when N = 3 or when M is odd and N >= 3, and 2 floor(M/2) + 1 from an explicit N on. All statements are proved in Lean 4.},
  pdfkeywords={sample compression, stable compression schemes, proper learning, VC dimension, hollow star number, thresholds, formal verification}
}

\setlist[enumerate]{label=(\alph*),align=left}

\begin{document}
\maketitle

\begin{abstract}
For functions true at exactly one point of each of $b$ copies of an $n$-point set with $n\ge1$, a
proper stable compression scheme of size $k$ exists if and only if $b(n-1)\le2k$, also under strong
stability; for every $c$ there is $m\ge2$ such that the classes of functions true at exactly one
point of each block, on $m$ blocks of $m$ points and on one block of $m$ points and $m-1$ blocks of
$2$ points, both have VC dimension $m$ and hollow star number $m$, the second has a strongly stable
proper stable compression scheme of size $m$, and every proper stable compression scheme for the
first has size more than $cm$. For one-sided thresholds on single coordinates of the grid
$\{0,\dots,N-1\}^M$, for $M\ge1$ the least size is $M$ when $N=3$ or when $M$ is odd and $N\ge3$,
and $2\fl{M/2}+1$ from an explicit $N$ on. All statements are proved in Lean~4.
\end{abstract}


This note registers the theorems of batches \texttt{B0023}, \texttt{B0025}, \texttt{B0027},
\texttt{B0030} and \texttt{B0032} of \cite{clarelab2026math}. They concern the least sizes of
proper stable compression schemes for two families of classes of Boolean functions. Each theorem
below states exactly what its Lean statement states.

\section{Statements}\label{sec:statements}

For $n\in\N$ we write $\rg n=\{0,\dots,n-1\}$, and we write $1$ for true and $0$ for false.

\emph{Compression schemes.} Let $X$ be a finite set and $C$ a set of functions
$X\to\{0,1\}$. An example is a pair $(x,y)\in X\times\{0,1\}$, and a sample is a set of examples. A
function $f$ fits a sample $S$ if $f(x)=y$ for all $(x,y)\in S$, and $S$ is realisable by $C$ if
some $f\in C$ fits $S$. A \emph{proper stable compression scheme of size $k$} for $C$ consists of
maps $\kappa$ and $\rho$ that assign to every sample $S$ a sample $\kappa(S)$ and a function
$\rho(S)\in C$ such that for every sample $S$ realisable by $C$
\[
  \kappa(S)\subseteq S,\qquad \card{\kappa(S)}\le k,\qquad \rho(S)\text{ fits }S,\qquad
  \rho(T)=\rho(S)\text{ for every sample }T\text{ with }\kappa(S)\subseteq T\subseteq S.
\]
It is \emph{strongly stable} if moreover $\kappa(T)=\kappa(S)$ for every such $T$.

\emph{Tuples of point functions.} For $b,n\in\N$ let $\Pt$ be the class of the functions
$f\colon\rg b\times\rg n\to\{0,1\}$ such that for every $i<b$ exactly one $x<n$ has $f(i,x)=1$.

\begin{theorem}[Proper stable compression of tuples of point functions]\label{thm:points}
For all $n,b,k\in\N$ with $n\ge1$, the class $\Pt$ has a proper stable compression scheme of size
$k$ if and only if $b(n-1)\le2k$.
\end{theorem}

\begin{theorem}[Strongly stable proper compression of tuples of point functions]\label{thm:strong}
For all $n,b,k\in\N$ with $n\ge1$, the class $\Pt$ has a proper stable compression scheme of size
$k$ that is strongly stable if and only if $b(n-1)\le2k$.
\end{theorem}

\emph{VC dimension and hollow star number.} For a class $C$ as above, a set $Y\subseteq X$ is
shattered by $C$ if every subset of $Y$ has the form $Y\cap\{x : f(x)=1\}$ with $f\in C$, and the
VC dimension of $C$ is the largest size of a shattered set. A sequence
$((x_1,y_1),\dots,(x_l,y_l))$ in $X\times\{0,1\}$ is realisable if some $f\in C$ has $f(x_j)=y_j$
for all $j$; its neighbours are the sequences obtained by changing exactly one of the labels $y_j$.
A \emph{hollow star} is a sequence that is not realisable while all its neighbours are. The class
$C$ has \emph{hollow star number} $m$ if there is a hollow star of length $m$ and every hollow star
has length at most $m$.

For $m\in\N$ let $A_m$ be the class of the functions on the disjoint union of $m$ blocks of $m$
points that are $1$ at exactly one point of each block, and let $B_m$ be the class of the functions
on the disjoint union of one block of $m$ points and $m-1$ blocks of $2$ points that are $1$ at
exactly one point of each block.

\begin{theorem}[Equal VC dimension and hollow star number with proper stable compression sizes more than any constant factor apart]\label{thm:families}
For every $c\in\N$ there is $m\ge2$ such that $A_m$ and $B_m$ both have VC dimension $m$ and hollow
star number $m$, the class $B_m$ has a proper stable compression scheme of size $m$ that is strongly
stable, and every proper stable compression scheme of size $k$ for $A_m$ has $cm<k$.
\end{theorem}

\emph{One-sided thresholds.} For $M,N\in\N$ let $\Th$ be the class of the functions
$h_{j,a}\colon\rg N^M\to\{0,1\}$, $h_{j,a}(x)=1$ if and only if $x_j\ge a$, for $j<M$ and
$0\le a\le N$.

\begin{theorem}[Proper stable compression of one-sided thresholds on single coordinates of the grid]\label{thm:thresholds}
Let $M,N,k\in\N$.
\begin{enumerate}
\item If $M\ge1$, then $\Th$ has a proper stable compression scheme of size $2\fl{M/2}+1$.
\item If $M\ge1$ and $N\ge3$, then every proper stable compression scheme of size $k$ for $\Th$ has
  $M\le k$.
\item If $M$ is odd and $N\ge3$, then $\Th$ has a proper stable compression scheme of size $k$ if and
  only if $M\le k$.
\item If $M\ge1$, then $H_{M,3}$ has a proper stable compression scheme of size $k$ if and only if
  $M\le k$.
\item If $M\ge1$, then every proper stable compression scheme of size $k$ for $H_{M,2}$ has
  $\ceil{M/2}\le k$, and $H_{M,2}$ has a proper stable compression scheme of size $\fl{M/2}+1$.
\end{enumerate}
\end{theorem}

Say that $B\in\N$ \emph{works} for $M$ if for all $N,k\in\N$ with $N\ge B$ the class $\Th$ has a
proper stable compression scheme of size $k$ if and only if $2\fl{M/2}+1\le k$. Part (a) of the
next theorem replaces the theorem \texttt{R0071} of batch \texttt{B0030}, which states that for
every $M\ge1$ some $B$ works for $M$.

\begin{theorem}[Explicit grid side lengths from which proper stable compression of one-sided thresholds needs exactly $2\fl{M/2}+1$ examples]\label{thm:explicit}
\leavevmode
\begin{enumerate}
\item For every $M\ge1$, let $g(u)=4^{Mu^{2M}}+1$ for $u\in\N$ and let $g^M$ be the $M$-fold iterate
  of $g$; then $g^M(1)+1$ works for $M$.
\item The number $1$ works for $M=1$, and $0$ does not.
\item For every odd $M\ge3$, the number $3$ works for $M$, and $2$ does not.
\item For every even $M\ge2$, the number $3$ does not work for $M$.
\item The number $5$ works for $M=2$, and $4$ does not.
\end{enumerate}
\end{theorem}

\section{Earlier work}\label{sec:earlier}

\emph{\Cref{thm:points,thm:strong}.} Record~744 of \cite{BousquetCP} states that the least size of
a proper stable labelled compression scheme for the full cube on $d$ points is $\ceil{d/2}$ for
every $d\ge1$, with a scheme whose compression map is stable as well, and record~1157 states that
this least size for the class of singletons of an $n$-element set lies between $\ceil{(n-1)/2}$ and
$n-1$. The first is the case $n=2$, $b=d$ of \cref{thm:points,thm:strong}, and the lower bound of
the second is the case $b=1$. New is the exact value for all $b$ and $n$, with and without strong
stability.

\emph{\Cref{thm:families}.} The hollow star number is defined in
\cite[Definition~3, p.~6]{BHMZProper}, and \cite[Section~6, p.~14]{BHMZProper} asks whether the
optimal size of a stable proper compression scheme is always characterised by the hollow star
number together with the VC dimension. \Cref{thm:families} gives, for every $c$, two classes with
the same VC dimension $m$ and the same hollow star number $m$, one with a proper stable compression
scheme of size $m$ and one with none of size at most $cm$.

\emph{\Cref{thm:thresholds,thm:explicit}.} \cite[Proposition~11, p.~14]{WuStable} states, for
$M\ge1$ and $N\ge2$, that the least size of a proper stable compression scheme for the class $\Th$
lies between $(M-1)/2$ and $2M-1$. New are the exact least sizes for $N=3$ and for odd $M$ with
$N\ge3$, the lower bound $M$ for $N\ge3$, the bounds for $N=2$, the least size $2\fl{M/2}+1$ for all
$N$ from the explicit bound of \cref{thm:explicit}(a) on, and, for odd $M$ and for $M=2$, the
numbers in \cref{thm:explicit}(b), (c) and (e) that work while their predecessors do not.

\section{Lean}\label{sec:lean}

{\raggedright The formal proofs are in the directories \path{batches/B0023}, \path{batches/B0025},
\path{batches/B0027}, \path{batches/B0030} and \path{batches/B0032} of \cite{clarelab2026math} at
commit \href{https://github.com/clareLab/math/tree/\rev/batches}{\texttt{\rev}}; each of the five
directories was last changed at commit \texttt{\brev}. The file
\path{batches/B0023/B0023/Statements/Basic.lean} defines proper stable compression schemes of size
$k$ as the structure \texttt{B0023.Statements.Compression} and the class $\Pt$ through
\texttt{B0023.Statements.point}; \path{batches/B0027/B0027/Statements/Basic.lean} defines strongly
stable schemes as \texttt{B0027.Statements.StrongCompression}, the VC dimension and the hollow star
number as \texttt{B0027.Statements.vcDimOf} and \texttt{B0027.Statements.HollowStarNumber}, and
the classes $A_m$ and $B_m$ as \texttt{B0027.Statements.evalA} and
\texttt{B0027.Statements.evalB}; \path{batches/B0025/B0025/Statements/Main.lean} defines $\Th$ as
\texttt{B0025.Statements.Thresholds} and the existence of a scheme as
\texttt{B0025.Statements.HasScheme}; and \path{batches/B0032/B0032/Statements/Main.lean} defines
the bound of \cref{thm:explicit}(a) and the relation ``works'' as
\texttt{B0032.Statements.explicitBound} and \texttt{B0032.Statements.Works}. The statements of
\cref{thm:points,thm:strong,thm:families,thm:thresholds,thm:explicit} are the propositions
\texttt{B0023.Statements.ProperStableCompression},
\texttt{B0027.Statements.StrongProperStableCompression},
\texttt{B0027.Statements.TwoFamilies}, \texttt{B0025.Statements.ThresholdCompression} and
\texttt{B0032.Statements.ExplicitThreshold}, and the replaced statement of batch \texttt{B0030} is
\texttt{B0030.Statements.LargeGridCompression}. The files \path{Verify.lean} of the five batches
prove them as the theorems \texttt{B0023.R0063}, \texttt{B0027.R0067}, \texttt{B0027.R0068},
\texttt{B0025.R0065}, \texttt{B0032.R0073} and \texttt{B0030.R0071} and print their axioms. The
directories of \texttt{B0025}, \texttt{B0027}, \texttt{B0030} and \texttt{B0032} hold unchanged
copies of the files of the earlier batches of the group on which their proofs depend. Every batch
is built with Lean~4 version~4.36.0 and Mathlib at commit
\texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}.\par}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

@misc{clarelab2026math,
  author    = {{clareLab}},
  shortauthor = {{ClareLab}},
  title     = {{clareLab/math}},
  howpublished = {GitHub repository, commit d1d3dbe6},
  year      = {2026},
  url       = {https://github.com/clareLab/math}
}

@misc{BousquetCP,
  author    = {Bousquet, Olivier},
  title     = {Combinatorial Parameters Database},
  howpublished = {GitHub repository, records 744 at commit 6f9b2293 and 1157 at commit 27062aba},
  year      = {2026},
  url       = {https://github.com/obousquet/Combinatorial-Parameters}
}

@misc{WuStable,
  author    = {Wu, Changlong},
  title     = {An Exponential Separation Between Stable and Unrestricted Sample Compression},
  howpublished = {Hexagon preprint hexagon:2612.04045v1},
  date      = {2026-12-18},
  url       = {https://hexagonmath.org/2612.04045v1}
}

@inproceedings{BHMZProper,
  author    = {Bousquet, Olivier and Hanneke, Steve and Moran, Shay and Zhivotovskiy, Nikita},
  title     = {Proper Learning, {Helly} Number, and an Optimal {SVM} Bound},
  booktitle = {Proceedings of Thirty Third Conference on Learning Theory},
  series    = {Proceedings of Machine Learning Research}, volume = {125},
  year      = {2020}, pages = {582--609},
  url       = {https://proceedings.mlr.press/v125/bousquet20a.html},
  eprinttype = {arxiv}, eprint = {2005.11818v1},
  addendum  = {Page numbers refer to arXiv:2005.11818v1}
}

\end{document}